%% file: main.tex
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The maximum number of transversals in a Latin square},pdfauthor={Emma Vine},
  pdfsubject={Extremal combinatorics and Latin squares},
  pdfkeywords={Latin squares, transversals, abelian groups, stability, permanent}}
\usepackage[capitalise,noabbrev]{cleveref}
\input{notation}

\begin{document}
\title[The maximum number of Latin transversals]{The maximum number of transversals in a Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\subjclass[2020]{Primary 05B15, 05D99. Secondary 05A16, 05D05}
\keywords{Latin square, transversal, abelian group, stability, permanent}
\begin{abstract}
Let $M_n$ denote the largest number of transversals in a Latin square
of order $n$. In units of $e^{-1/2}(n!)^2/n^{n-1}$, the maximum tends to
$1/2$ for $n\equiv2\pmod4$ and to $1$ for all other orders.
For every fixed $\delta>0$ and all sufficiently large $n$, any square
with at least $1/2+\delta$ units differs in $O_\delta(n)$ cells from a
relabelled addition table of an abelian group whose elements sum to zero.
Along any sequence with $n\to\infty$, the count tends to one unit if
and only if the squares eventually differ from such tables in $o(n)$
cells. At all sufficiently large odd orders and multiples of four,
every maximizer is such a table. The proof recovers the group from
stationary values of a trilinear form. These results have been formally
verified in Lean.
\end{abstract}
\maketitle
\input{introduction}

\input{directions}

\input{edits}

\input{stability}

\input{rounding}

\input{local}

\input{rigidity}

\input{construction}

\input{lean-status}

\input{disclosure}

\appendix
\input{localization}

\input{words}

\input{references}
\end{document}

%% file: notation.tex
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\T}{\mathfrak T}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\bOne}{\mathbf 1}
\newcommand{\HH}{d_{\mathrm H}}
\newcommand{\wh}{\widehat}
\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}

\newcommand{\ii}{\mathrm i}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\half}{\tfrac12}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]

%% file: introduction.tex
\section{Introduction}

\subsection{The question}
A transversal of a Latin square is a set of cells meeting every row,
column and symbol once. Write $T(L)$ for the number of transversals of $L$.
How large can $T(L)$ be, and which squares come close to the maximum?
Put
\[
  M_n=\max_{L\text{ of order }n} T(L),
  \qquad B_n=\frac{(n!)^2}{n^n},\qquad \T_n=e^{-1/2}nB_n .
\]
An addition table suggests the scale $\T_n$. There is an obstruction
to using this example at every order. A transversal in the table of
a finite abelian group $A$ gives, on summing the entries along it,
$\sum_{a\in A}a=2\sum_{a\in A}a$. At order twice an odd number this is
impossible. The same obstruction leaves a trace even when the maximum
is taken over \emph{all} Latin squares.

\begin{theorem}\label{thm:max}
As $n\to\infty$,
\[
 \frac{M_n}{\T_n}=
 \begin{cases}
  \half+o(1)& n\equiv2\pmod4,\\
  1+o(1)& n\not\equiv2\pmod4 .
 \end{cases}
\]
\end{theorem}

Call an abelian group \emph{admissible} if its elements sum to zero.
We use the same adjective for any Latin square $P$ admitting three
bijections $a,b,c$ from its row, column and symbol sets to such a group,
with $c(P(x,y))=a(x)+b(y)$. Thus relabellings are independent in the
three parts. Let $\HH(L,P)$ count the cells in which the symbols differ.

\begin{theorem}\label{thm:structure}
For every fixed $\delta>0$ there is a constant $C_\delta$ such that, for
all sufficiently large $n$, every Latin square $L$ of order $n$ satisfying
\[
 T(L)\ge(\half+\delta)\T_n
\]
has $\HH(L,P)\le C_\delta n$ for some admissible $P$.
\end{theorem}

\begin{theorem}\label{thm:stable}
Along any sequence of Latin squares of orders $n\to\infty$,
$T(L)/\T_n\to1$ if and only if there are admissible squares $P$ with
$\HH(L,P)=o(n)$ for all sufficiently late terms of the sequence.
For all sufficiently large $n$ odd or divisible by four,
every maximizer is admissible.
\end{theorem}

In particular the value of the maximum at these latter orders is
\emph{exactly} the largest count among abelian addition tables of order $n$.
One must still compare the groups. We leave open the identification
of the maximizing squares at orders $2\bmod 4$. The constant in
\cref{thm:structure} may depend on the excess over one half.

\subsection{Previous work}
McKay, McLeod and Wanless~\cite{MMW} studied $M_n$, computed small
cases and gave general bounds. In their concluding questions
\cite[Section 5]{MMW} they ask which squares attain the maximum,
singling out abelian group tables and turn-squares. For all sufficiently
large odd orders and multiples of four, \cref{thm:stable} answers the
question about abelian tables up to independent relabellings. At orders
$2\bmod4$, turn-squares give the asymptotic maximum by
\cref{sec:construction}. Whether they attain the exact maximum at
all such large orders remains open.

The upper bound of
Taranenko~\cite{Tar} and the lower bound of Glebov and Luria~\cite{GL}
give $\log M_n=n\log n-2n+o(n)$. This leaves room for a constant
factor even when the polynomial factors are fixed.

Eberhard, Manners and Mrazovi\'c~\cite[Theorems 1.2 and 1.4]{EMM}
obtained the count for group tables satisfying the Hall--Paige
condition, including the first relative correction. The leading
factor multiplying $e^{-1/2}B_n$ is the order of the abelianization.
In particular the admissible abelian examples already give
$(1+o(1))\T_n$. Their result on quasirandom Latin squares~\cite{EMMq}
instead gives $(1+o(1))e^{-1/2}B_n$ under a spectral assumption,
and for almost every square.

Tang and Zhao~\cite[Theorem 1.1]{TZ} obtained the leading exponential
term for the number $T_{n-1}(L)$ of partial transversals of size $n-1$.
Lee~\cite[Corollary 2.2]{Lee} determined the leading correction to the
logarithm of the total count over all sizes and the typical deficit.
For deficit one, the partial transversal estimate of Vine~\cite{Vine}
gives $T_{n-1}(L)=(1+O(n^{-1/2}))n\T_n$ uniformly. Indeed, the main
term there is $n^2 B_n\exp(-(n-1)^2/(2n^2))$. Deleting one of the
$n$ cells of a transversal gives $nT(L)\le T_{n-1}(L)$, since the
missing row, column and symbol determine the deleted triple.
Together with the group examples this already gives the second line of \cref{thm:max}.
The issues here are the first line and the converse questions about
structure. The proof below also gives the second line directly.

\subsection{How the factor one half arises}
Consider the trilinear form obtained by averaging a product of three
functions over the cells of a square. A transversal count depends on
both the values and the phases at its large stationary directions.
We give an additive formula that remains valid when these contributions
cancel. The analytic estimate is proved in the appendix.

There are two different uses of a large collection of directions.
Near one unit, their values on columns separate the columns so well
that, after we identify the symbols with the columns using one row,
most row permutations commute \emph{exactly}. This gives a regular
abelian action. A separate estimate for transversals through prescribed
cells shows that a small nonempty edit of an admissible square decreases
the count.

Above one half, the columns need no longer be separated by that argument.
Instead we multiply functions and round the products back to stationary
directions. Two subsets of more than half of a finite set have to meet.
This observation closes the multiplication law and produces a finite
abelian group. A priori its order and the three label sets may be wrong.
To resolve this, we retain the complex phases in the count. The sum
over characters becomes the probability of one value of a sum of
independent random variables. A second use of the threshold one half
forces the labels to be bijective after a bounded number of changes.
In the opposite direction, a family of switches in a cyclic table gives
the required lower bound at orders $2\bmod4$.

%% file: directions.tex
\section{Stationary directions}\label{sec:stationary}

Let $X_1,X_2,X_3$ be disjoint sets of size $n$. Regard a cell as
a triple $p=(x,y,L(x,y))$ and write $v\in p$ for its three letters.
Use the uniform probability measure on each part. In this section
we allow a probability law $\mu$ on triples for which any two
coordinates are independent uniform letters. A Latin square gives
such a law, of mass $n^{-2}$ on each of its cells. Put
\[
  \Lambda(u)=\E_\mu u_1(x)u_2(y)u_3(z),\qquad
  \ip{f}{g}=\E\ov f g .
\]
Use the shorthand $u_v$ for a coordinate and
$u(p)=\prod_{v\in p}u_v$. If $\norm{u_i}_2=1$ for each $i$, we call
$u$ a unit triple. Then $|\Lambda(u)|\le1$ by Cauchy--Schwarz and
pairwise independence. We use the word \emph{stationary} for a unit
triple such that, for some real $\lambda>0$,
\begin{equation}\label{eq:stat}
 \E_\mu\Big[\prod_{w\in p\setminus\{v\}}u_w\ \Big|\ v\in p\Big]
       =\lambda\ov{u_v}\qquad(v\in X_1\cup X_2\cup X_3).
\end{equation}
In particular $\Lambda(u)=\lambda$. We identify stationary triples
that differ by three constant phases of product one. Write
$\cA_\eps$ for a set of representatives of all such classes of
value at least $1-\eps$. It includes the class of $\bOne=(1,1,1)$.
Define
\[
 \tau(u)=1-\lambda,\qquad Z(u)=\prod_v\ov{u_v},\qquad
 W(u)=\lambda^n Z(u).
\]
Both products $Z,W$ are independent of the representative and
$|Z|\le1$ by the arithmetic-geometric mean inequality. The conjugation
in $Z$ will determine a sign in a Fourier inversion.

\begin{proposition}[Stationary sum]\label[proposition]{prop:sum}
For some absolute $\eps_*>0$ and each fixed $0<\eps\le\eps_*$,
uniformly over Latin squares of order $n$,
\begin{equation}\label{eq:formula}
       \frac{T(L)}{\T_n}=\frac1n\sum_{u\in\cA_\eps} W(u)+o(1).
\end{equation}
More generally, if $w=n^2\mu$ for any law as above, then
\[
 \operatorname{per} w =
 \sum_{\pi:X_1\simeq X_2}\ \sum_{\sigma:X_1\simeq X_3}
      \prod_{x\in X_1}w(x,\pi(x),\sigma(x))=O(nB_n),
\]
where the sums range over bijections and the constant is absolute.
\end{proposition}

The second assertion will be used only for a square with prescribed
deletions. We prove both assertions in
\cref{sec:localization,sec:words}. The error in \eqref{eq:formula}
is additive. In particular it allows the sum to vanish.
We first collect the geometry that is used both in the proof and
in its applications.

\begin{lemma}\label[lemma]{lem:geometry}
For all sufficiently small $\eps>0$ the following statements hold.
\begin{enumerate}
\item For $u\in\cA_\eps$ one has
\[
 |u_v|\le 1/\lambda,\qquad
 \sum_{v\in X_i}\big||u_v|^2-1\big|\le 8n\tau(u).
\]
\item Distinct classes satisfy $|\ip{u_i}{u'_i}|\le12\eps$ in every
part, and $|\cA_\eps|\le(1+16\eps)n$.
\item If $a$ is a unit triple with $|\Lambda(a)|\ge1-\xi$,
$0\le\xi\le\eps$, there is a stationary triple of value at least
$1-\xi$ whose distance from $a$ in each part, after multiplication
by an independent phase, is at most $24\sqrt{\xi}$ in $L^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The conditional laws of the other two letters in \eqref{eq:stat}
have uniform marginals. Cauchy--Schwarz gives the pointwise bound.
Now sum the positive parts of $|u_v|^2-1$ and use the fact that
the signed sum is zero.

Write $A_i$ for conditional expectation from the other two coordinates
to the $i$th. It contracts the $L^2$ norm on the product space.
With $r_i=|\ip{u_i}{u'_i}|$, apply Cauchy--Schwarz for the positive
form $I-A_i^*A_i$ to $u_j\otimes u_k$ and $u'_j\otimes u'_k$,
where $\{i,j,k\}=\{1,2,3\}$. By \eqref{eq:stat} the two diagonal
entries are at most $2\eps$. Hence
$\lambda\lambda' r_i\le r_j r_k+2\eps$, so $r_i\le r_j r_k+6\eps$.
For $x=\max r_i$ this gives $x(1-x)\le6\eps$.
Either $x\le12\eps$ or $x\ge1-12\eps$, in which case every
$r_i\ge1-18\eps$.

To settle the latter case, fix a unit function in one slot.
The resulting bilinear form on the other two spaces has
Hilbert--Schmidt norm at most one. Indeed its kernel in probability
coordinates is the conditional expectation of that function given the
other two letters. With $u_i$ fixed the entry at $(u_j,u_k)$ is
$\lambda$, leaving a remainder of Hilbert--Schmidt norm at most
$\sqrt{2\eps}$. Write $u'_i=c_i u_i+q_i$ with $q_i\perp u_i$
and $s=\max\norm{q_i}_2\le6\sqrt\eps$. For a maximizing index $i$,
test the stationary equation for $u'$ against $q_i$. The term with
both other factors parallel vanishes by stationarity of $u$.
Each term with one more perpendicular factor is at most
$\sqrt{2\eps}s^2$ by the preceding remainder estimate. Thus
\[
 (1-\eps)s^2\le2\sqrt{2\eps}s^2+s^3.
\]
It follows that $s=0$, and positivity of the values forces the three
phases to have product one.

Take any $J$ distinct classes and let $G_i$ be their Gram matrix in
part $i$. With $D$ diagonal with entries $\lambda$, contraction gives
$D\ov{G_i}D\le G_j\circ G_k$ in positive semidefinite order, where
$\circ$ is entrywise multiplication. The squared Hilbert--Schmidt
norm is increasing in this order, since
$\tr(B^2-A^2)=\tr((B-A)(B+A))\ge0$ for $0\le A\le B$.
With $M=\max_i\norm{G_i}_{\HS}^2$ we obtain
\[
 J^2/n\le M,\qquad (1-\eps)^4 M\le J+144\eps^2 M .
\]
The first bound uses rank at most $n$, the second the overlap bound
off the diagonal. They imply the asserted size bound, in particular
finiteness.

Finally maximize $|\Lambda(b)|$ on unit triples with
$s=\max_i(1-|\ip{a_i}{b_i}|^2)^{1/2}\le1/10$.
In the parallel and perpendicular expansion about $a$, the all-parallel
term has modulus at most $\sqrt{1-s^2}$. For each of the six terms
with one or two perpendicular factors, fix a parallel slot and use
the same Hilbert--Schmidt remainder estimate at $a$. Hence
\[
 |\Lambda(b)|\le\sqrt{1-s^2}+3\sqrt{2\xi}(s+s^2)+s^3
 \le 1-\tfrac25s^2+5\sqrt\xi\,s .
\]
The maximum is interior for small $\eps$ and has $s\le16\sqrt\xi$,
by comparison with $a$. A phase makes its value positive. Maximizing
separately on each sphere gives \eqref{eq:stat}. The minimum chordal
distance in each part is at most $\sqrt2\,s$.
\end{proof}

%% file: edits.tex
\section{Admissible tables and local changes}\label{sec:edits}

\subsection{The value at a group}
In an abelian group the sum of all elements is the sum of the elements
of the subgroup killed by two, by pairing each element with its
negative. This subgroup is a vector space over $\mathbb F_2$.
Its sum is zero except in dimension one. In particular every group
of order $2q$ with $q$ odd that is abelian has nonzero sum, by
Cauchy's and Lagrange's theorems. Admissible examples at all the
remaining orders are given by a cyclic group at odd order and
$\Z/2\Z\times\Z/(n/2)\Z$ at multiples of four.

For an admissible table $P$, a partial transversal of size $n-1$
always extends. Summing the labelling identity gives
$c(z)=a(x)+b(y)$ for the missing letters, so
$nT(P)=T_{n-1}(P)$. We can also read its leading term directly
from \eqref{eq:formula}. Each character $\chi$ of the group gives
the triple $(\chi\circ a,\chi\circ b,\ov{\chi\circ c})$ of value
one and $Z=1$. These $n$ classes are distinct by orthogonality.
All remaining terms together have modulus at most $16\eps n$ by
\cref{lem:geometry}. Taking $n$ to infinity and then $\eps$ to
zero gives, uniformly,
\begin{equation}\label{eq:admissible}
 T(P)=(1+o(1))\T_n,\qquad
 T(L)\le(1+o(1))\T_n\quad\text{for every Latin square }L .
\end{equation}
For the latter bound just use $|W|\le1$ for every class.
This proves the assertion of \cref{thm:max} away from $2\bmod4$.

\subsection{Prescribing a bounded number of cells}
We need upper bounds at specified letters, including those for which
the number of completions is unusually large.

\begin{lemma}\label[lemma]{lem:holes}
Fix $b$. Delete any $d\le b$ letters in each part, with $m=n-d$.
The number of partial transversals of size $m$ avoiding these letters is
\[
 O_b\left(n\frac{(m!)^2}{n^m}\right).
\]
In particular the number of transversals containing $d$ distinct
prescribed cells is $O_b(n^{-d}\T_n)$.
\end{lemma}

\begin{proof}
Restrict the indicator of the Latin triples to the remaining parts
to get $w_{ijk}$. Write
\[
 a_{ij}=1-\sum_k w_{ijk},\quad
 b_{ik}=1-\sum_j w_{ijk},\quad c_{jk}=1-\sum_i w_{ijk}.
\]
All are nonnegative. Put
\[
 x_i=\sum_j a_{ij}=\sum_k b_{ik},\quad
 y_j=\sum_i a_{ij}=\sum_k c_{jk},\quad
 z_k=\sum_i b_{ik}=\sum_j c_{jk}.
\]
Write $t=\sum_i x_i=\sum_j y_j=\sum_k z_k$. Each of $x_i,y_j,z_k$ is at most $d$. For instance in a retained row,
at most $d$ retained columns have a deleted symbol. Set $R=1+3d/m$
and complete the array by
\begin{equation}\label{eq:fill}
 R w'_{ijk}=w_{ijk}+\frac{a_{ij}+b_{ik}+c_{jk}}m
   +\frac{3d-x_i-y_j-z_k}{m^2}+\frac{t}{m^3}.
\end{equation}
The added terms are nonnegative. Summing on $k$ gives
$1+(x_i+y_j)/m+(3md-mx_i-my_j-t)/m^2+t/m^2=R$.
The other two line sums follow by symmetry. Thus $w'/m^2$ is a
probability law with uniform pairs. By positivity and \cref{prop:sum}
the count is at most
\[
 R^m\operatorname{per}w'=O\left(e^{3d}m(m!)^2/m^m\right).
\]
Use $(n/m)^m\le e^d$ to finish. For compatible prescribed cells
remove them from a transversal and delete their letters. The map
is injective and $n!/m!\ge(n/2)^d$ for $n>2b$. Incompatible cells
give count zero.
\end{proof}

\begin{proposition}\label[proposition]{prop:cost}
Let $L,P$ be Latin squares, $s=\HH(L,P)$ and $r=s/n$.
Uniformly for large orders,
\begin{align}
 |T(L)-T(P)|&=O(r\T_n),\label{eq:lipschitz}\\
 T(L)&=T(P)(1-r+O(r^2))\quad\text{if $P$ is admissible}.\label{eq:loss}
\end{align}
In particular some absolute $\eta_0>0$ has the property that
$T(L)<T(P)$ whenever $P$ is admissible and $0<s\le\eta_0 n$.
\end{proposition}

\begin{proof}
Let $D$ be the set of changed cells. For $X=L,P$, denote by $H_X$
the number of transversals meeting $D$, by $U_X$ the sum of the
one-cell counts over $D$, and by $V_X$ the sum of the two-cell counts
over ordered distinct pairs in $D$. A transversal meeting $D$ in $k$
cells contributes $\bOne_{\{k>0\}}$, $k$, $k(k-1)$ respectively.
The transversals avoiding $D$ are common to both squares. Thus
\[
 T(L)-T(P)=H_L-H_P,\qquad 0\le U_X-H_X\le V_X .
\]
By \cref{lem:holes}, $U_X=O(r\T_n)$ and $V_X=O(r^2\T_n)$, giving
\eqref{eq:lipschitz}.

If $P$ is admissible, translations of the rows and columns, with the
sum translation on the symbols, act transitively on its cells.
Each cell lies on $T(P)/n$ transversals, so $U_P=rT(P)$.
Along a transversal of $L$, the defects $a(x)+b(y)-c(L(x,y))$
sum to zero. A single changed cell is therefore impossible and
$H_L\le V_L$. Consequently
\[
 0\le T(L)-(1-r)T(P)=(U_P-H_P)+H_L\le V_P+V_L .
\]
Apply \eqref{eq:admissible} to get \eqref{eq:loss}. The linear term
dominates for $0<r\le\eta_0$ with $\eta_0$ small enough.
\end{proof}

%% file: stability.tex
\section{Near one unit}\label{sec:stable}

We prove \cref{thm:stable}. Its reverse implication follows immediately
from \eqref{eq:admissible} and \eqref{eq:lipschitz}. The main point in
the forward implication is to find a common identification of columns
with group elements that controls \emph{all} rows, even those for which
the initial estimates are poor.

For a complex number $a$ let $\phi(a)$ be $a/|a|$ if $a\ne0$, and $1$
otherwise. For a triple $v$ of functions of modulus one define its cost
by
\[
   \mathcal E(v)=\frac1n\sum_p |v(p)-1|^2
               =2n(1-\Re\Lambda(v)).
\]
Here and below sums over $p$ run over the $n^2$ cells.
For a stationary $u$ of value at least $1-K/n$ in $\cA_\eps$ we have
\begin{equation}\label{eq:flat}
 \sum_{v\in X_i}|\phi(u_v)-u_v|\le 8K,\qquad
 \sum_{v\in X_i}|\phi(u_v)-u_v|^2\le 8K,\qquad
 \mathcal E(\phi(u))\le120K .
\end{equation}
The first two inequalities follow from \cref{lem:geometry}, since
$|t-1|$ and $(t-1)^2$ are both at most $|t^2-1|$ for $t\ge0$.
For the third use $|\phi(u)(p)-1|\le2|u(p)-1|$ and
$\E_\mu|u(p)-1|^2\le\lambda^{-6}-2\lambda+1\le30(1-\lambda)$
for the values considered here.

\subsection{Separation of columns}
Fix a sufficiently small $\kappa>0$, set $\eps=\kappa/10^4$, and
suppose $T(L)\ge(1-\kappa/100)\T_n$. For sufficiently large $n$,
\eqref{eq:formula} gives
$\sum_{\cA_\eps}\lambda^n\ge(1-\kappa/50)n$.
Retain $\cB=\{u\in\cA_\eps:n(1-\lambda)\le\kappa\}$.
Every other term has modulus at most $e^{-\kappa}\le1-\kappa/2$,
and $|\cA_\eps|\le(1+16\eps)n$. Thus $J=|\cB|\ge0.9n$.
Index $\cB$ by $i$ and write
$(f_i,g_i,\ov{h_i})$ for the three phase functions. At the finer
threshold $\kappa/n$ the overlap bound in \cref{lem:geometry} and
\eqref{eq:flat} imply, for $i\ne k$,
\[
 \left|\sum_y\ov{g_i(y)}g_k(y)\right|
 \le 12\kappa+8\kappa+16\kappa=36\kappa .
\]
For a fixed column $y$ put $F_y(t)=\sum_i\ov{g_i(y)}g_i(t)$.
Expanding the square gives $\sum_t|F_y(t)|^2\le nJ+36\kappa J^2$.
Since $F_y(y)=J$, for $z\ne y$ we get
$|F_y(z)|^2\le(1/9+36\kappa)J^2\le J^2/4$, and hence
\begin{equation}\label{eq:sepcol}
   \sum_i|g_i(y)-g_i(z)|^2\ge J .
\end{equation}

\subsection{Commuting permutations}
Write $U_x(y)=L(x,y)$ and
\[
 E_x=\sum_{i,y}|h_i(U_x(y))-f_i(x)g_i(y)|^2 .
\]
By \eqref{eq:flat}, $\sum_x E_x\le120\kappa Jn$.
Choose $x_0$ minimizing $E_x$ and put $R_x=U_{x_0}^{-1}U_x$ and
$a_{i,x}=\ov{f_i(x_0)}f_i(x)$. These permutations act on columns.
Comparing both rows at the same symbol gives
\[
 D_x=\sum_{i,y}|g_i(R_xy)-a_{i,x}g_i(y)|^2\le2(E_x+E_{x_0}),
 \qquad \sum_xD_x\le480\kappa Jn .
\]
The two products of the scalar multipliers in either order are equal.
Compare $g_i(R_xR_z y)$ and $g_i(R_zR_x y)$ along the two paths
via $a_{i,x}a_{i,z}g_i(y)$. The squared modulus of a sum of four errors is at most
four times the sum of their squared moduli. By \eqref{eq:sepcol} and
permutation invariance,
\[
 H(x,z)=|\{y:R_xR_z y\ne R_zR_x y\}|\le d_x+d_z,
 \quad d_x=8D_x/J,\qquad \sum_x d_x\le qn,\quad q=3840\kappa .
\]
The good rows $G=\{x:d_x\le1/4\}$ number at least
$(1-4q)n\ge3n/4$. For two such rows $H(x,z)\le1/2$ is an integer,
so their permutations commute.

\subsection{A common base column}
Let $A$ be the group generated by these good permutations. It is
abelian and transitive. Indeed the images of two given columns under
the good rows form sets of size $|G|$ by the Latin property, and
so intersect. A transitive abelian permutation group is regular,
since an element fixing one column fixes all its translates.
Put $b(x,y)=|\{z:R_xR_z y\ne R_zR_x y\}|$, whence
$S=\sum_{x,y} b(x,y)\le2qn^2$.
Choose $y_0$ with $n\sum_x b(x,y_0)\le S$. For every row let $T_x$
be the unique element of $A$ taking $y_0$ to $R_x y_0$. These
elements run through $A$ once. Identifying a column with the unique
element taking $y_0$ to it, and using $U_{x_0}$ to label symbols,
we obtain an abelian table $P(x,y)=U_{x_0}(T_x y)$.

If $R_xy\ne T_xy$, the sets
\[
 \{R_z y:z\in G,\ R_xR_z y=R_z R_xy\},\qquad
 \{R_z y_0:z\in G,\ R_xR_z y_0=R_z R_xy_0\}
\]
are disjoint. On the second set $R_x=T_x$ because $T_x$ commutes
with the good permutations. At a common point the first relation
would then imply $R_xy=T_xy$ by cancellation. Their sizes give
$b(x,y)+b(x,y_0)\ge2|G|-n\ge n/2$ at every difference. Summing yields
\[
 (n/2)\HH(L,P)\le2S,\qquad \HH(L,P)\le30720\kappa n .
\]
By \eqref{eq:lipschitz}, $T(P)>0$ when $\kappa$ is small enough.
Thus $P$ is admissible by the sum obstruction.

For any desired positive bound on $\HH(L,P)/n$, first choose
$\kappa$ small enough and then take $n$ sufficiently large. Choosing
a closest admissible square at each such order proves the forward
implication. At odd orders and multiples of four, \eqref{eq:admissible}
provides a competitor with count $(1+o(1))\T_n$. Every maximizer is
therefore eventually within $\eta_0 n$ cells of an admissible table,
so \cref{prop:cost} forces equality. This proves \cref{thm:stable}.

%% file: rounding.tex
\section{Reconstructing labels above one half}\label{sec:round}

We now assume $T(L)\ge(1/2+\delta)\T_n$ with $\delta>0$ fixed.
Choose $0<d\le1/100$ with $16d\le\delta$, set $K=1/d$, and fix
$0<\eps\le\min(\eps_*,d/100)$ small enough for \cref{lem:geometry}.
The constants implicit in the next three sections may depend on $d$.
Let $\cB$ consist of the classes in $\cA_\eps$ with $n(1-\lambda)\le K$.
For all large $n$ we have
\begin{equation}\label{eq:density}
 |\cA_\eps|\le(1+d)n,\qquad
 \Re\sum_{\cA_\eps} W\ge(1/2+15d)n,\qquad
 \sum_{\cA_\eps\setminus\cB}|W|\le 2dn .
\end{equation}
These follow from \cref{lem:geometry}, \eqref{eq:formula} and
$e^{-K}\le d$. In particular $|\cB|\ge(1/2+d)n$ and
$2|\cB|>|\cA_\eps|$.

For unit triples use the distance modulo independent constant phases
\[
  \rho(u,v)=\max_i\min_{|c|=1}
         \left(\sum_{x\in X_i}|u_x-cv_x|^2\right)^{1/2}.
\]
It satisfies the triangle inequality and is unchanged by multiplying
both entries by the same triple of functions of modulus one. Distinct
representatives in $\cA_\eps$ have $\rho\ge\sqrt n$ by the overlap
bound. We say a triple is flat when each of its entries has modulus
one. Products and conjugates below are pointwise.

\begin{lemma}\label[lemma]{lem:round}
There is a subset $H$ with $\cB\subseteq H\subseteq\cA_\eps$ carrying an
abelian group law. Denoting its points by $u_g$ for $g\in H$, we can
choose flat triples $s_g$ with
\[
 \mathcal E(s_g)=O(1),\qquad \rho(u_g,s_g)=O(1),\qquad
 \rho(s_{g+h},s_gs_h)=O(1)
\]
uniformly for all $g,h$.
\end{lemma}

\begin{proof}
A flat triple $w$ of bounded cost satisfies $\Re\Lambda(w)\ge1-O(1/n)$.
By \cref{lem:geometry} it is at bounded $\rho$-distance from a unique
point $R(w)\in\cA_\eps$. More precisely
$\rho(w,R(w))\le24\sqrt{\mathcal E(w)}$ for large $n$.
Uniqueness for any fixed bound follows from separation.
Costs are unchanged by conjugation and satisfy
$\mathcal E(wv)\le2(\mathcal E(w)+\mathcal E(v))$ on flat triples.

Put $P=120K$. For $b\in\cB$, let $t_b=\phi(b)$ of cost at most $P$
by \eqref{eq:flat}, so $R(t_b)=b$. Take $H$ to consist of all $R(w)$
with $\mathcal E(w)\le4P$ and choose one such witness $s_g$ for
each $g\in H$. We claim that every flat $w$ of cost at most $16P$
is at bounded distance from a witness. Indeed the map
\[
 b\longmapsto R(wt_b),\qquad b\in\cB,
\]
is defined since the products have cost at most $34P$. It is injective,
since a collision would put $t_b,t_{b'}$ at bounded distance by
cancelling $w$, and hence $b=b'$. By \eqref{eq:density} its image
meets $\cB$. Say $R(wt_b)=c\in\cB$. Then $w$ is at bounded distance
from $t_c\ov{t_b}$, a triple of cost at most $4P$. This proves the
claim. All bounds involve only a fixed number of triangle inequalities
with costs at most $34P$, independently of $|H|$.

Define addition by sending $s_gs_h$ to the index of its nearby witness.
Define zero and negation by doing the same for $\bOne$ and $\ov{s_g}$.
The claim applies in each case. Distinct witnesses are at distance at
least $\sqrt n-O(1)$, so these choices are unique for large $n$.
Both associations of a triple product lie within bounded distance of
$s_gs_hs_k$, and thus have the same index. The identities for a
commutative group follow in the same way from commutativity of
multiplication, $s_g\bOne=s_g$ and $s_g\ov{s_g}=\bOne$.
\end{proof}

\subsection{From multiplication to characters}
Let $G=\wh H$ be the character group, written additively, and put
$Q=|G|$. Index the points furnished by \cref{lem:round} by
$\chi\in\wh G$ via the evaluation isomorphism $H\simeq\wh G$.
A labelling $a$ assigns an element $a_v\in G$ to every letter.
Use the conventions
\[
 \Delta_p=\sum_{v\in p}a_v,\qquad B_0=\sum_v a_v,\qquad
 (\chi a)_v=\chi(a_v).
\]
In this notation the symbol label has the opposite sign from the
output label in an addition table.

\newpage
\begin{lemma}\label[lemma]{lem:labels}
For a constant $C\ge1$ independent of $n$ one can choose $a$ so that
\begin{align}
  &\rho(u_\chi,\chi a)^2\le C\quad(\chi\in\wh G),\qquad
             |\{p:\Delta_p\ne0\}|\le Cn,\label{eq:defect}\\
  &Q\le n+C,\qquad |\{a_v:v\in X_i\}|\ge n-C\quad (1\le i\le3).
                                                        \label{eq:size}
\end{align}
\end{lemma}

\begin{proof}
Work first in a single part and use the original indices $g\in H$.
Choose phases $c_{gh}$ so that
\[
 e_{gh}(x)=|s_{g+h}(x)-c_{gh}s_g(x)s_h(x)|^2,
 \qquad \sum_x e_{gh}(x)\le M
\]
for a fixed $M$. Choose $x_0$ minimizing $\sum_{g,h}e_{gh}(x_0)$.
For $f_x(g)=s_g(x)\ov{s_g(x_0)}$, cancellation of $c_{gh}$ gives
\[
 \sum_{x,g,h}|f_x(g)f_x(h)-f_x(g+h)|^2
       \le 2\sum_{x,g,h}(e_{gh}(x)+e_{gh}(x_0))\le4MQ^2 .
\]
For a function $f$ of modulus one on $H$ put
$F_\psi=\sum_h f(h)\ov{\psi(h)}$. By Parseval,
$\sum_\psi|F_\psi|^2=Q^2$, and applied to
$h\mapsto f(g)f(h)-f(g+h)$ it gives
\[
 \sum_\psi|f(g)-\psi(g)|^2|F_\psi|^2
       =Q\sum_h|f(g)f(h)-f(g+h)|^2 .
\]
Choose $a_x\in\wh H$ minimizing $\sum_g|f_x(g)-a_x(g)|^2$.
Bounding the minimum by the weighted average shows that
$T_g=\sum_x|s_g(x)-s_g(x_0)a_x(g)|^2$ satisfies
$\sum_g T_g\le4MQ$. For any fixed $g$ choose $h$ with
$T_h+T_{g+h}\le8M$. Compare $c_{gh}s_gs_h$ with $s_{g+h}$ and
use the two approximations for $h$ and $g+h$. Cancelling the
unit factors gives
\[
 \sum_x\left|s_g(x)-
   \ov{c_{gh}}s_{g+h}(x_0)\ov{s_h(x_0)}a_x(g)\right|^2
     \le 2M+4(T_h+T_{g+h})\le34M .
\]
Thus we have a uniform estimate for every $g$ in each of the
three parts.

Let $c_\chi$ be the product of the three approximating scalars.
Telescoping the product on each cell and using that each letter
appears in $n$ cells, we get from \cref{lem:round}
\[
 \sum_p|c_\chi\chi(\Delta_p)-1|^2=O(n)
\]
uniformly. Take $p_0$ minimizing the sum of these errors over $\chi$.
By the squared triangle inequality,
$\sum_{p,\chi}|\chi(\Delta_p)-\chi(\Delta_{p_0})|^2=O(nQ)$.
A difference of labels contributes exactly $2Q$ by orthogonality.
Subtract $\Delta_{p_0}$ from every row label. This only changes
a scalar in the approximation, and gives \eqref{eq:defect}.

For $\chi\ne1$, write $b_i=\sum_{v\in X_i}\chi(a_v)$.
Comparing $u_\chi$ with $u_1$ in this part gives
$|b_i|\le12\eps n+O(\sqrt n)\le n/2$ by \cref{lem:geometry}
and \eqref{eq:defect}. Let $Dn$ bound the number of nonzero defects.
Off these cells each character value is the conjugate of the product
on the other two letters. Summing and using pairwise independence,
\[
 n|b_i|\le |b_j|\,|b_k|+2Dn .
\]
Taking the largest of the three gives $|b_i|\le4D$ for all $i$.
For the label multiplicities $N_y$ in one part, with support size $s$,
orthogonality now gives
\[
 Q\sum_y N_y^2\le n^2+16QD^2 .
\]
The sum of squares is at least $n$ and at least $3n-2s$, since
$k^2\ge3k-2$ at positive integers. The first bound and $Q\le2n$
give $Q-n\le32D^2$. The second gives
$2Q(n-s)\le n(n-Q)+16QD^2$. As $s\le Q$ and $2Q-n\ge2dn$,
we obtain $(2Q-n)(n-s)\le16QD^2$ and $n-s\le16D^2/d$.
Increasing $C$ proves \eqref{eq:size}.
\end{proof}

%% file: local.tex
\section{The probability behind the stationary sum}\label{sec:local}

For a letter $v$, its star comprises the $n$ cells containing it.
Write $b_v$ for the number of cells in this star with $\Delta_p\ne0$.
Choose a small positive parameter $\theta$ and a set $E$ of exceptional
letters of bounded size such that $b_v\le\theta n$ for $v\notin E$.
A cell avoiding $E$ is called ordinary. Construct a $G$-valued
random variable $Y$ by adding the following independent contributions.
\begin{itemize}
\item For each $v\in E$, choose a cell uniformly from its entire star
and take its defect $\Delta_p$.
\item For each ordinary cell $p$, take $\Delta_p$ with probability
$1/n$, and zero otherwise.
\end{itemize}
Two exceptional stars use independent choices even where they meet.
For any $\chi\in\wh G$ put $\Omega_p=\chi(\Delta_p)$ and
$D_p=\Omega_p-1$. Then
\begin{equation}\label{eq:law}
 \E\chi(Y)=
 \prod_{v\in E}\left(1+\frac1n\sum_{p\ni v}D_p\right)
 \prod_{p\ {\rm ordinary}}\left(1+\frac{D_p}{n}\right).
\end{equation}

\begin{lemma}\label[lemma]{lem:localchar}
Fix $C\ge1$. Suppose $|\{p:\Delta_p\ne0\}|\le Cn$,
$\lambda(u)\ge3/4$, $u$ is stationary, and
$\rho(u,\chi a)^2\le C$. If $|E|\le B$ then
\[
  W(u)=\ov{\chi(B_0)}\,\E\chi(Y)+O_C(\theta)+O_{C,B}(n^{-1/2}).
\]
In particular the constant multiplying $\theta$ is independent of $B$.
\end{lemma}

\begin{proof}
Put $\zeta_v=\chi(a_v)$. For $v\in X_i$ define
\[
 m_i=\frac1n\sum_{w\in X_i}\ov{u_w}\zeta_w,\quad
 x_v=m_i u_v\ov{\zeta_v},\quad e_v=1-x_v,\quad
 r=\lambda\prod_i m_i,\qquad
 1+z_v=\ov{u_v}\zeta_v/m_i .
\]
The last definition is valid for large $n$. Indeed orthogonal
projection of $\zeta$ onto $u$ in a part gives
\[
 \sum_{v\in X_i}e_v=n(1-|m_i|^2)=\sum_{v\in X_i}|e_v|^2\le C .
\]
In particular $|m_i|^2>1/2$, $\sum_{v\in X_i}z_v=0$, and we have
the exact identity
\begin{equation}\label{eq:localprod}
 W(u)=\ov{\chi(B_0)}\,r^n\prod_v(1+z_v).
\end{equation}
This step keeps the product of the three scalars. No entry of $u$
is inverted.

Within a cell use subscripts $1,2,3$ for the corresponding letters.
By stationarity, for $v\in X_i$ with remaining parts $j,k$,
\begin{equation}\label{eq:star}
 n r(1+z_v)=\sum_{p\ni v}\Omega_p x_jx_k .
\end{equation}
Summing over $v\in X_i$ gives $\sum_p\Omega_p x_j x_k=n^2r$.
Also $\sum_p\Omega_p x_1x_2x_3=n^2r$ by the value of the form.
Summing the three pair identities and subtracting twice the latter
one cancels all linear errors, giving
\[
 \sum_p\Omega_p-n^2r
    =\sum_p\Omega_p(e_1e_2+e_2e_3+e_3e_1-2e_1e_2e_3).
\]
For a pair, the sum with $\Omega_p$ replaced by one has modulus
at most $C^2$ by pairwise independence and the projection identity.
Its remaining part costs at most $2\sqrt{Cn}\,C$ by Cauchy--Schwarz,
since $\sum_p|e_i e_j|^2\le C^2$. The triple costs at most
$C\sqrt{nC}$ before the factor two. It follows that
\begin{equation}\label{eq:scalar}
 n(r-1)=n^{-1}\sum_pD_p+O_C(n^{-1/2}),\qquad r=1+O_C(n^{-1}).
\end{equation}

Set $d_v=n^{-1}\sum_{p\ni v}D_p$. Expanding $x_jx_k$ in
\eqref{eq:star}, the two linear terms without $D_p$ cost at most
$2C$ in total, since each other letter occurs once. Those with $D_p$
cost at most $4\sqrt{Cb_v}$, and the quadratic term at most $C$.
Since $|1+z_v|\le4$, \eqref{eq:scalar} gives
\[
 |z_v-d_v|=O_C((1+\sqrt{b_v})/n),\qquad |d_v|\le2b_v/n .
\]
Thus $\sum_v|z_v|=O_C(1)$ as $\sum_v b_v\le3Cn$.
Away from $E$ the maximum of $|z_v|$ is at most
$2\theta+O_C(n^{-1/2})$.

Replace $1+z_v$ by $1+d_v$ on $E$, at total cost
$O_{C,B}(n^{-1/2})$ by telescoping. For the other factors compare
their sums of increments. By $\sum_v z_v=0$ and \eqref{eq:scalar},
\[
 n(r-1)+\sum_{v\notin E} z_v
  =\frac1n\sum_{p\ {\rm ordinary}} D_p+O_{C,B}(n^{-1/2}).
\]
Indeed $\sum_{v\in E}d_v$ removes every cell hitting $E$ once,
up to overcounting of at most $B^2$ incidences, since two letters
determine at most one cell. For any finite family with
$\sum |t_i|\le U$ we have
\[
 \left|\prod_i(1+t_i)-\exp\Big(\sum_i t_i\Big)\right|
 \le e^{2U}\sum_i|t_i|^2
\]
by telescoping and the exponential series. Apply this to $n$ copies
of $r-1$ and the $z_v$ off $E$, and to $D_p/n$ on the ordinary
cells. Their absolute sums and those of the exceptional increments
are bounded in terms of $C$ alone. The claimed error now follows
from \eqref{eq:law} and \eqref{eq:localprod}.
\end{proof}

Choose $\theta\le1/100$ so small that the first error in
\cref{lem:localchar} is at most $d/2$ for the constant in
\cref{lem:labels}. Then take $E=\{v:b_v>\theta n\}$. Its size is at
most $3C/\theta$, so the second error is at most $d/2$ for large $n$.
Because $\cB\subseteq H\subseteq\cA_\eps$, \eqref{eq:density} gives
$\Re\sum_{\chi}W(u_\chi)\ge(1/2+13d)n$. Character orthogonality,
the preceding lemma and $Q\le(1+d)n$ imply
\begin{equation}\label{eq:mass}
 Q\Prob(Y=B_0)=\sum_\chi\ov{\chi(B_0)}\,\E\chi(Y)
       \ge (1/2+11d)n,\qquad
 \Prob(Y=B_0)\ge1/2+d .
\end{equation}
The real part in this argument is essential. An estimate on the
modulus of the stationary sum by itself would not locate the atom.

%% file: rigidity.tex
\section{An atom of mass greater than one half}\label{sec:rigidity}

We finish the proof of \cref{thm:structure}. All uses of $O(1)$ below
are uniform in the labelling, with the constants in \cref{lem:labels}
and the bound on $|E|$ now fixed.

\subsection{Recentering the stars}
If independent variables on an abelian group have a sum taking value
$x$ with probability at least $1/2+d$, then each has a value of
probability at least $1/2+d$, and the sum of those values is $x$.
To prove this, write the sum as $V+W$ and choose a value $a$ of $V$
such that $t=\Prob(W=x-a)\ge1/2+d$ by averaging. Put $r=\Prob(V=a)$.
Every other value of $V$ requires a different value of $W$, of
probability at most $1-t$. Thus
\[
 1/2+d\le rt+(1-r)(1-t)=1/2+(2t-1)(r-1/2).
\]
This gives $r\ge1/2+d$ and permits induction on the remaining variables.

By \eqref{eq:mass} the majority values of the stars, denoted $\mu_v$,
sum to $B_0$, since ordinary trials have majority value zero. Put
$\mu_v=0$ outside $E$ and define
\[
 b(v)=a_v-\mu_v,\qquad D(p)=\sum_{v\in p}b(v).
\]
Thus $\sum_v b(v)=0$. We continue to use the original random variable
$Y$. In the star of an exceptional letter $v$, at most
$(1/2-d)n+|E|$ cells have $D(p)\ne0$, because at most $|E|$ cells
meet another exceptional letter. At a nonexceptional letter the
corresponding bound is $n/100+|E|$.

In each part retain one representative of each original label and
discard exceptional representatives. This leaves $n-O(1)$ letters
with distinct $b$-labels. Suppose two distinct letters of a part
have the same $b$-label. Index both stars by letters of the next part.
In each star exclude cells with $D(p)\ne0$ and those whose third
letter was not retained. For large $n$ we exclude strictly fewer
than half of the indices in each star. A common remaining index
forces the same label, hence the same letter, in the third part.
Two letters determine a unique cell, a contradiction.
Thus each $b$-labelling is injective, so $Q\ge n$.

\subsection{The cost of a missing label}
Suppose $Q>n$ and choose a missing $b$-label $m_i$ in each part.
Give a cell $p$ a mark of type $i$ when
\[
              D(p)=b(p_i)-m_i .
\]
A mark forces $D(p)\ne0$. For fixed $i$ the other two labels must
sum to $-m_i$. Each of their image sets has size $n$, hence there
are between $2n-Q$ and $n$ marks of this type. Each such pair
of letters determines exactly one cell.

Remove all marks on cells meeting two exceptional letters, and all
marks on cells that meet $E$ and carry two or more marks.
Only $O(1)$ marks are removed. Indeed two exceptional letters
determine at most one cell. Two marks of types $i,j$ and defect $h$
force the three labels in the corresponding order to be
$h+m_i,h+m_j,-h-m_i-m_j$. Fixing one of the letters fixes $h$,
and hence the cell by injectivity.

Let $U_h,V_h$ be the numbers of remaining marks of defect $h$ on
ordinary and on other cells, respectively, divided by $n$.
Put $V=\sum_h V_h$. For large $n$,
\begin{equation}\label{eq:marks}
  2.97\le\sum_h(U_h+V_h)\le3,\qquad
  U_h\le0.03,\qquad U_h+V_h\le1.5 .
\end{equation}
For each type and $h$, the relevant letter in that part, if it
exists, is fixed by its label $h+m_i$. Its star has at most $n/2$
new nonzero defects. For ordinary marks the letter is outside $E$
and the original defect is unchanged on the counted cells,
giving at most $n/100$ per type. This proves \eqref{eq:marks}.

\subsection{Two moments}
For $r$ unit complex numbers $z_j$, put $H=\sum_j(1-\Re z_j)$.
Cauchy--Schwarz gives $|\sum_j(z_j-1)|^2\le2rH$, whence
\[
 \left|1+\frac1n\sum_j(z_j-1)\right|^2
       \le1-2(1-r/n)H/n\le\exp(-2(1-r/n)H/n).
\]
In each ordinary factor of \eqref{eq:law} use $r=1$.
For the star of $v\in E$ multiply its factor by $\chi(-\mu_v)$
and omit zero increments. At most $n/2$ increments remain because
$\mu_v$ is a majority value. Every retained nonordinary mark lies
in just one star and is alone on its cell, with $D(p)=\Delta_p-\mu_v$.
An ordinary cell bears at most three marks. Keeping only the resulting
nonnegative losses in the exponent yields
\[
 |\E\chi(Y)|\le e^{-Y_\chi},\qquad
 Y_\chi=\sum_h W_h(1-\Re\chi(h)),\qquad
 W_h=0.33\,U_h+\half V_h .
\]
Indeed $3\cdot0.33\le1-1/n$ for $n\ge100$.
Write $R=\sum_h W_h$. By \eqref{eq:marks} we have $W_0=0$,
$0\le W_h\le3/4$ and
\begin{equation}\label{eq:mom}
 0.98+0.17V\le R\le1.5,\qquad
 \sum_h W_h^2\le 0.01 R+3V/8 .
\end{equation}
For the latter bound multiply each of the two terms defining $W_h$
by $W_h$ and use $0.33\,U_h\le0.01$.

For a uniform character, orthogonality gives $\E_\chi Y_\chi=R$ and
$\E_\chi Y_\chi^2\le R^2+\sum W_h^2$, by bounding the square of a
real part by the squared modulus. For $x\ge0$ use
\[
 e^{-x}\le P(x)=1-\tfrac{11}{16}x+\tfrac3{20}x^2.
\]
To check it, $e^x\ge(1+x/4)^4$ and
\begin{align*}
 20480\big((1+x/4)^4P(x)-1\big)
 &=x\big(625(2x-3)^2+8x^2-4x+775\\
 &\hspace{35mm}+(1044x+185x^2+12x^3)(x-2)^2\big)\ge0 .
\end{align*}
Fourier inversion and \eqref{eq:mom} imply
\[
 \Prob(Y=B_0)\le\E_\chi e^{-Y_\chi}
  \le1-\tfrac{11}{16}R+\tfrac3{20}(R^2+0.01R+3V/8)
  \le0.481 .
\]
For the last inequality use $R^2\le2.48R-1.47$ on $[0.98,1.5]$,
then $R\ge0.98+0.17V$ and $0\le V\le3$. This contradicts
\eqref{eq:mass}.

We conclude that $Q=n$, so the three $b$-labellings are bijective.
If $S$ denotes the sum of all group elements then $3S=0$ by the
recentering and $2S=0$ by inversion. Hence $S=0$.
The table $P$ defined by $-b(P(x,y))=b(x)+b(y)$ is admissible.
A cell where $L$ differs from $P$ has $\Delta_p\ne0$ or meets $E$,
so there are at most $(C+|E|)n$ differences. This proves
\cref{thm:structure}.

%% file: construction.tex
\section{Orders twice an odd number}\label{sec:construction}

At these orders no admissible group exists. \Cref{thm:structure}
therefore gives $M_n/\T_n\le1/2+o(1)$. For the reverse inequality
we use a deterministic choice of switches in the family of
turn-squares studied by Parker and others, discussed in~\cite{MMW}.
The useful feature of the choice is that every letter sees exactly
the same number of switches.

Let $n=2q$ with $q$ odd, $A=\Z/q\Z\times\Z/2\Z$ and $h=(0,1)$.
For $S\subset\Z/q\Z$ with $|S|=s$ put
\[
  L_S((x,i),(y,j))=(x+y,i+j)+\bOne_{\{y-x\in S\}}h .
\]
This is Latin, since in each row or column the first output determines
the other first coordinate and the second output then determines
the other bit. In a row or column each value of $y-x$ occurs twice.
This also holds for a fixed symbol with first coordinate $z$, since
$y-x=z-2x$ and $2$ is invertible modulo $q$.

Each character $\chi$ of $A$ gives the triple
$(\chi,\chi,\ov\chi)$. Its product on a cell is one or $\chi(h)$
according as the cell is unchanged or switched. The same average
holds in every star, so these are stationary triples when $4s<n$,
of values
\[
 \lambda_\chi=
 \begin{cases}
 1&\chi(h)=1,\\
 1-4s/n&\chi(h)=-1.
 \end{cases}
\]
As the sum of the elements of $A$ is $h$, their phases are
$Z=\chi(h)$. Half of the $n$ distinct classes have each sign.

If $s=o(n)$ these classes all belong to $\cA_\eps$ for any fixed
sufficiently small $\eps$ and large $n$. The other classes cost at
most $16\eps n$ in the sum. Applying \eqref{eq:formula} and letting
$\eps$ tend to zero gives
\[
  \frac{T(L_S)}{\T_n}=\frac{1-(1-4s/n)^n}{2}+o(1).
\]
For fixed $s$ the limit is $(1-e^{-4s})/2$, and choosing
$s=\lfloor\sqrt q\rfloor$ makes it $1/2$.
This proves \cref{thm:max}.

%% file: lean-status.tex
\section*{Formal verification}
The accompanying Lean 4.36.0 development, with Mathlib 4.36.0,
contains the statements and proofs of
\cref{thm:max,thm:structure,thm:stable}.
The definition of the maximum ranges over all Latin squares on
three labelled copies of a finite set. The stability statement
allows arbitrary sequences of orders tending to infinity.
The conclusion on exact maximizers is the reduction to admissible
abelian tables. It does not choose between different admissible groups.

The code proves the Latin stationary formula with its additive
error, the prescribed-deletion and prescribed-cell bounds, the cost
of edits and the deterministic construction. For the deletion bound
it completes the restricted array as in \eqref{eq:fill}, deletes one
more triple and uses the weighted partial matching estimate
of~\cite{Vine}. For admissible tables it uses the exact completion
identity and the size $n-1$ estimate. Both earlier estimates are
included in the accompanying library as
\texttt{NearTransversals.weighted\_all\_sizes} and
\texttt{NearTransversals.near\_estimate}.
The proof here uses the
stationary formula and a direct bound for weighted full diagonals.
We make no separate formalization claim for that general weighted
assertion, for the particular numerical constants in the proof, or
for the historical comparisons.

%% file: disclosure.tex
\section*{Use of artificial intelligence}
The author directed the project and selected the questions and results.
Astra 6.3, used through Codex, and Neon developed the original mathematical
arguments. Astra 6.3 also developed the final proofs, wrote the Lean
formalization and the manuscript, and checked references. Separate sessions
of the same model were used for mathematical review and for the audit of the
formal statements. Claude Opus 5.6 (Anthropic) was used for a further
literature search, a last check of the formal statements and small edits of
the text.
No human expert has reviewed the proofs.

%% file: localization.tex
\section{Localization of the coefficient}\label{sec:localization}

We prove \cref{prop:sum} for the normalization of
\cref{sec:stationary}. We include the localization argument to make
explicit why the stationary values alone, without a lower bound on
the answer, suffice. The proof uses the high-degree projections
from the partial transversal problem~\cite{Vine}. At full size every
stationary class can contribute.

\subsection{The coefficient pairing}
In this appendix the variables $z_i\in\C^{X_i}$ have the Euclidean
norm. A unit function $u_i$ in probability coordinates corresponds
to $u_i/\sqrt n$ in these variables. Let
\[
 F(z)=n^{3/2}\Lambda(z),\qquad Q(z)=\prod_v(\sqrt n\,z_v).
\]
Both have supremum norm at most one on the three unit spheres.
For polynomials homogeneous of degree $n$ in each block set
\[
 [G,P]=\frac1{(n!)^3}\sum_\gamma \gamma!\,G_\gamma\ov{P_\gamma}
   =\frac{1}{\pi^{3n}(n!)^3}
       \int_{\C^{3n}}G(z)\ov{P(z)}e^{-\norm z^2}\,dz .
\]
Here $\gamma$ is a multi-index, the subscripts denote coefficients
and $dz$ is Lebesgue measure. The equality follows by integration
in one complex variable at a time. This pairing is unitary invariant
in each block. The squarefree coefficient in $F^n$ counts ordered
diagonals, with a factor $n^{-n/2}$, so
\begin{equation}\label{eq:coef}
 [F^n,Q]=\operatorname{per}w/B_n,\qquad w=n^2\mu .
\end{equation}

\begin{lemma}\label[lemma]{lem:local}
Fix $0<\delta<1$. Suppose $P$ has the above multidegree, is bounded
by $(n+1)^6$ on the three unit spheres, and there satisfies
$|P|\le e^{-\delta n}$ wherever $|F|\ge1-\delta$.
Then $|[F^n,P]|\le e^{-c_\delta n}$ for all sufficiently large $n$,
uniformly in $\mu$ and $P$, for some $c_\delta>0$.
\end{lemma}

\begin{proof}
The flattenings of the tensor of $F$ are contractions into the
Hilbert--Schmidt class. In fact, fixing a unit vector in one slot
gives the conditional expectation kernel used in
\cref{lem:geometry}, in orthonormal coordinates. Write $M(y)$ for
the resulting matrix, linear in the vector $y$ in that slot.
We use the following construction separately in each block.
For positive $L$ let
\[
 f(y)=\tfrac14\tr((M(y)^*M(y))^2),\quad
 x=\arg\min_y\left(\tfrac12\norm{z-y}^2+(L/n)f(y)\right),
 \quad p=z-x .
\]
For $A=M(y)$ and $B=M(b)$ the second real derivative in direction
$b$ is
\[
 \tfrac12\norm{A^*B+B^*A}_{\HS}^2+\norm{BA^*}_{\HS}^2
 \le 2\norm{A^*B}_{\HS}^2+\norm{BA^*}_{\HS}^2.
\]
Thus $f$ is convex and its real Hessian has trace at most
$6\norm y^2$. Indeed for $B_j=M(e_j)$ both
$\sum_j B_jB_j^*$ and $\sum_j B_j^*B_j$ are at most $I$ by the
other two flattenings. Sum over $e_j$ and $\ii e_j$. The minimum
is unique by strict convexity and coercivity, and smooth in $z$ by
$x+(L/n)\nabla f(x)=z$ and the inverse function theorem.
Euler's identity and comparison with $y=0$ give
\begin{equation}\label{eq:prox}
 \Re\ip{x}{p}=4(L/n)f(x)\ge0,\quad
 \norm{x},\norm p\le\norm z,\quad
 \norm{M(x)}_{\op}\le (2n\norm z^2/L)^{1/4}.
\end{equation}
For $H=(L/n)\nabla^2 f(x)$ the real derivative
$Dp=I-(I+H)^{-1}$ lies between zero and $I$, and is at most $H$.

Reassemble the blocks and put $b=sz+p$ for $0<s<1$.
In the Gaussian integral we may replace $\ov z$ by $\ov b$ in
the conjugate polynomial and the exponent, multiplying by
$\det(\partial_{\ov z}\ov b)$. To see this, put
$W=(1-t)\ov z+t\ov b$, $A=\partial_{\ov z}W$ and let $J_j$ be the
determinant obtained by replacing column $j$ of $A$ by $\partial_t W$.
For any entire function $U(z,W)$ we have
\[
 \partial_t\big(U(z,W)\det A\big)
       =\sum_j\partial_{\ov z_j}\big(U(z,W)J_j\big).
\]
The derivatives on $U$ agree by $AJ=(\det A)\partial_tW$.
When the determinants are differentiated, terms from different
columns cancel in pairs by equality of mixed partials. Apply this
with $U=F(z)^n\ov{P(\ov W)}\exp(-\sum_j z_j W_j)$.
The real part of $\sum z_j W_j$ is at least $s\norm z^2$ by
\eqref{eq:prox}. All remaining factors and their needed derivatives
have polynomial growth for fixed $n$, since twice differentiating the
equation for $x$ uses $(I+H)^{-1}$ of norm at most one and a third
derivative of $f$ linear in $x$. Integration by parts therefore gives
the claimed change. The complex linear part of $Dp$ is positive,
being the average of $Dp$ and its conjugate by multiplication by $\ii$.
Its trace is bounded by the real trace estimate above. Consequently
\[
 |\det(\partial_{\ov z}\ov b)|\le
 s^{3n}\exp\left(\frac{6L}{sn}\norm z^2\right).
\]

Take $\eta>0$ small in terms of $\delta$, $s=\eta^2$ and $L=\eta^{-14}$.
Set $R^2=s\norm z^2/n$, $v=p/\sqrt n$ and $a_i=\norm{v_i}$.
For large $n$ the determinant cost is absorbed by replacing the
Gaussian density by
\[
 d\nu=(s/\pi)^{3n}\exp(-(1-\eta)s\norm z^2)\,dz ,
 \qquad \nu(\C^{3n})=(1-\eta)^{-3n}.
\]
The exponent still supplies $\exp(-n\sum_i a_i^2)$.
We have $\norm{b/\sqrt n-v}\le\eta R$ and
\[
 |F(z/\sqrt n)-F(v)|\le C\eta(1+R)^3
\]
for an absolute $C$. Indeed each of the three replacements
uses a matrix of operator norm at most $2^{1/4}\eta^3\sqrt R$
by \eqref{eq:prox} and two vectors of norm at most $R/\eta$.
Using $n!\ge(n/e)^n$ and homogeneity, the absolute integral is
bounded by the integral against $\nu$ of $|P(\widehat b)|\,D^n$,
where $\widehat b_i=b_i/\norm{b_i}$ and
\[
 D=e^{3-\sum_i a_i^2}
       \big(|F(v)|+C\eta(1+R)^3\big)\prod_i(a_i+\eta R).
\]
A zero block gives a zero integrand. Up to an additive error at most
$C'\eta(1+R)^6$, the last expression equals
\[
 |F(\widehat v)|\prod_i a_i^2 e^{1-a_i^2},
\]
interpreted as zero at a zero block. This follows by expansion since
every fixed power times $e^{-t^2}$ is bounded on $t\ge0$.
Each factor $a_i^2e^{1-a_i^2}$ is at most one.

To finish, first fix $R_0$ so large that $D\le e^{R^2/8}$ for
$R\ge R_0$, using the polynomial bound just obtained.
The contribution there is at most
$(n+1)^6 e^{-nR_0^2/8}(3/4-\eta)^{-3n}$ by integrating
$e^{nR^2/4}$. On $R\le R_0$, a norm $a_i$ outside $[1/2,2]$
makes its factor less than $0.54$. Otherwise $\widehat b_i$
and $\widehat v_i$ differ by at most $4\eta R_0$. Either
$|F(\widehat b)|<1-\delta$ and $D\le1-\delta+O_{R_0}(\eta)$,
or $|P(\widehat b)|\le e^{-\delta n}$ and
$D\le1+O_{R_0}(\eta)$. Choosing $\eta$ sufficiently small absorbs
the mass of $\nu$ and proves the lemma.
\end{proof}

\subsection{Separation into sectors}
Fix a sufficiently small absolute $\alpha>0$ to be chosen in
\cref{sec:words}. Put $m=\lfloor\alpha n\rfloor$. For $u\in\cA_\eps$
let $\Pi_u$ retain in each block just the terms with degree at most
$m$ in the orthogonal complement of the line $\C u_i$.
The orthogonal projections here are for the coefficient pairing,
as one sees in orthonormal coordinates along these lines.
We claim that for $0<\eps\le\alpha/10^6$ sufficiently small and fixed,
\begin{equation}\label{eq:caps}
 [F^n,Q]=\sum_{u\in\cA_\eps}[\Pi_u F^n,Q]+O(e^{-c_\eps n}) .
\end{equation}
No simultaneous diagonalization of the different projections is needed.

Indeed each individual degree is a Fourier coefficient under rotation
of a subspace, so each product of degree cutoffs has supremum norm
at most $(n+1)^3$ on $Q$. Thus $P=Q-\sum_u\Pi_u Q$ has supremum
norm at most $(n+1)^6$ for large $n$. Suppose a component of a unit
vector has length $s$ and a polynomial of degree $n$ in that block
vanishes to order at least $q$ in this component. Its value is
bounded by its supremum norm times
$2^{-q}(1+3s^2)^{n/2}$. Scale the component by a complex variable,
divide by its $q$th power and use the maximum principle at radius two.

If $|F|\ge1-\eps$, \cref{lem:geometry} gives a representative whose
perpendicular components at this input have lengths at most
$24\sqrt\eps\le\sqrt\alpha/10$. Telescope the three block cutoffs in
$Q-\Pi_u Q$. Each term vanishes to order $m+1$ in a perpendicular
component. For every other class, a parallel component has length
at most $12\eps+\sqrt\alpha/10$, and its required degree is at least
$n-m$. The preceding bound makes the sum at most
$(3+2n)(n+1)^3 e^{-\alpha n/2}$ for sufficiently small $\alpha$.
This is at most $e^{-\eps n}$ for large $n$.
Apply \cref{lem:local} and move projections to the first argument
of the pairing to get \eqref{eq:caps}.

%% file: words.tex
\section{Evaluation of a sector}\label{sec:words}

We continue with the notation of \cref{sec:localization}.
We will show, uniformly over the stationary classes, that
\begin{align}
 |[\Pi_u F^n,Q]|&=O(1) &&\text{for every allowed law},\label{eq:all}\\
 [\Pi_u F^n,Q]&=e^{-1/2}\lambda^n Z(u)+o(1)
                          &&\text{for Latin squares}.\label{eq:latin}
\end{align}
Together with \eqref{eq:coef}, \eqref{eq:caps} and the class bound
these prove \cref{prop:sum}.

\subsection{The projected word}
Write $u_v=\phi_v a_v$, $a_v=|u_v|$, with $\phi_v=1$ at a zero.
Rotate both arguments of the pairing by substituting $\phi_v z_v$
for $z_v$. The test contributes a global phase
$\Phi=\prod_v\ov{\phi_v}$, the directions are now real, and the law in
$F$ acquires the weight $\omega(p)=\prod_{v\in p}\phi_v$.
In block $i$ let
\[
 e_v(z)=\sqrt n\, z_v,\qquad
 \ell_i=\frac1n\sum_{v\in X_i}a_v e_v,\qquad
 e_v^\perp=e_v-a_v\ell_i .
\]
Thus $\ell_i$ is the parallel linear form.
On expanding the three slots of $F$, the parallel term is
$\lambda\ell_1\ell_2\ell_3$ and the terms with just one
perpendicular slot vanish by \eqref{eq:stat}. There remain four
choices of an active row in the expansion, as follows.
\begin{itemize}
\item All three positions are active, with weight $\mu(p)\omega(p)$.
\item Positions $i,j$ are active and slot $k$ supplies $\ell_k$.
The weight at $(x,y)\in X_i\times X_j$ is $b_{ij}(x,y)/n^2$, where
\[
 b_{ij}(x,y)=\E_\mu[\omega(p)a_{p_k}\mid p_i=x,p_j=y]
                      -\lambda a_xa_y .
\]
\end{itemize}
Every active position contributes its form $e_v^\perp$.
The subtracted rank-one term changes nothing since
$\sum_{v\in X_i}a_v e_v^\perp=0$. Its coefficient $\lambda$ is the
orthogonal projection coefficient. Conditional expectation contracts
the norm, so $\norm{b_{ij}}_2^2\le1-\lambda^2$ and $|b_{ij}|\le6$
by \cref{lem:geometry}. In particular the total variation of a
two-letter row is at most $\sqrt{2\tau}$.

Choose $j$ active rows in $F^n$, with a prescribed one of these four
choices for each. The coefficient is $\binom nj\lambda^{n-j}$.
In any block with $l$ active positions we discard the term if $l>m$.
Otherwise, let $d_v$ be the multiplicity of each letter in the ordered
list of active positions of this block. Define the linear functional
$\mathcal M$ on polynomials of degree at most $n$ by
$\mathcal M(V^q)=n^q/(n)_q$, where $(n)_q=n!/(n-q)!$.
Pairing the block with its squarefree test gives the factor
\begin{equation}\label{eq:word}
 f_l=(-1)^l\mathcal M\left(
       \prod_{d_v=0}a_v\prod_{d_v>0}a_v^{d_v-1}(a_v^2-d_v V)\right).
\end{equation}
In fact, keeping $q$ unprojected forms $e_v$ and using $\ell_i$ in
the other $n-q$ slots gives zero for repeated kept letters, and
$n^q/(n)_q$ times the product of the missing amplitudes otherwise.
Expand each $e_v^\perp$. Of the $d_v$ occurrences we can keep
none or just one, with $d_v$ choices. This proves \eqref{eq:word}
including zero amplitudes. To obtain the sector, multiply the three
factors $f_l$, sum with the row weights and the above coefficients,
and multiply by $\Phi$. At $j=0$ the answer is $\lambda^n Z(u)$.

For $1\le j\le 3m$ put $\beta=\sqrt{j/n}$ and
$D_v=|a_v^2-1|$. Call a letter single if its total multiplicity
in the word is one. There is an absolute $C$ such that
\begin{equation}\label{eq:single}
 \left|\prod_{i=1}^3 f_{l_i}\right|
        \le C^j\prod_{v\ {\rm single}}(\beta+D_v).
\end{equation}
For a proof put $m_r=\mathcal M((V-1)^r)$. The identity
$n\mathcal M((V-1)P)=\mathcal M(V^2P')$ for $\deg P<n$ gives
$m_0=1$, $m_1=0$ and
\[
 (n-r+1)m_r=(r-1)(m_{r-2}+2m_{r-1})\qquad (2\le r\le n).
\]
For $r\le3j$ and $\beta\le1/16$, induction gives
$0\le m_r\le(24\beta^2)^{\lceil r/2\rceil}\le(5\beta)^r$,
since $(r-1)/(n-r+1)\le6\beta^2$. Expand in $V-1$ in each block.
The product of absent amplitudes is at most $e^{l/2}$ by the
arithmetic-geometric mean inequality. Each nonsingle present factor
has coefficient sum in absolute value at most $8^{d_v}$, and a
single costs at most $D_v+5\beta$. This proves \eqref{eq:single}.
For fixed $j$, the same argument gives an $O_j(1/n)$ error on
replacing all three $\mathcal M$ by evaluation at $1$.

\subsection{Summability}
Here we bound a prescribed sequence of row types before summing over
the $4^j$ choices. Write $d\nu_i$ for the absolute row weight, with
letters tagged by their parts. Its mass is at most six. Prescribing
one letter costs at most $6/n$ in mass, prescribing two distinct
letters at most $6/n^2$. We claim that if
\[
  1\le R\le j,\qquad R\beta\le1/48,\qquad
  \sqrt{2\tau}\le1/R ,
\]
then
\begin{equation}\label{eq:reveal}
 \int\prod_{v\ {\rm single}}(\beta+D_v)\prod_i d\nu_i
 \le C_0^j e^{3R\beta n\tau}\beta^{2j}R^{-j/6}
\end{equation}
for an absolute $C_0$. All integrals over letters are finite sums.

Set $D'_v=D_v/(1+R\tau/\beta)$, $W_v'=\beta+D'_v$,
$U_v=\beta+R D'_v$. Replacing $D$ by $D'$ costs at most
$\exp(3jR\tau/\beta)=\exp(3R\beta n\tau)$.
We have $\sum_vD'_v\le24n\beta/R$ by \cref{lem:geometry}.
Reveal the rows in an arbitrary order. With $E$ the set of letters
already seen, put
\[
 P_v=U_v/\beta+\bOne_{\{v\in E\}}/\beta^2.
\]
Then $\sum_v P_v\le30n$ because $|E|\le3j$. At a row with letter
set $A_i$, define
\[
 Q_i=1+\sum_{v\in A_i}P_v+
     \sum_{\substack{v,w\in A_i\\v\ne w}} P_vP_w
       + R\bOne_{\{|A_i|=2\}}
       + \frac R{\beta^4}\bOne_{\{\text{a previous triple equals } A_i\}} .
\]
For every history, $\int Q_i\,d\nu_i$ is bounded by an absolute
constant. The first three terms use the marginal bounds. The fourth
costs at most $R\sqrt{2\tau}$ and the last at most
$6Rj/(n^2\beta^4)=6R/j$. Integrating backwards bounds the integral
of $\prod_i Q_i$ by an absolute constant to the power $j$.

For a fixed realization, let $a$ be the number of old letters in
a row, $s$ its number of singles in the entire word, and set
\[
 p_i=2\min(a,2)+\min(s,2-\min(a,2)).
\]
Give $b_i$ the value one for a pair with $a=0$, a triple with $s=3$,
or a copy of an earlier triple, and zero otherwise. Then
\begin{equation}\label{eq:pay}
 \beta^{-p_i}R^{b_i}
       \prod_{v\in A_i\ {\rm single}} W_v'\le 16 Q_i .
\end{equation}
Indeed old letters cost $\beta^{-2}$ and singles cost $W_v'/\beta$,
both at most $P_v$, using at most two letters. Any leftover single
costs at most four. For a pair with $a=0$ expand
$R\prod_{\rm single}(1+D'_v/\beta)$ and use the extra $R$ in $Q_i$.
For three singles use $R W_v'W_w'\le5(U_v+U_w)$ and bound the third
factor by its $U$. A copy is covered by the last term of $Q_i$.

Average now over uniform orders of the rows, still at this same
realization. We claim
\[
 \E p_i\ge2,\qquad \E(p_i+b_i)\ge2+1/6 .
\]
A letter occurring in $r$ rows is old with probability $1-1/r$.
For a pair $p_i=2a+s$, so any letter in at least three rows
already gives a surplus $1/3$. Otherwise the pair comes first among
the rows touching it with probability at least $1/3$.
For a triple with $s=1$ use $p_i\ge1+3a/2$ and $\E a\ge1$.
For $s=2$ use $p_i=2+a$, and for $s=3$ use $b_i=1$.
If $s=0$, then $p_i\ge4a/3$. A letter occurring at least three
times gives $\E a\ge5/3$. In the remaining case each letter has
one partner row. With two or more different partners,
$\Prob(a=3)\le1/3$, giving $\E p_i\ge3-2/3$.
With one partner the two triples are identical and touch no other
row. Then $\E p_i=2$ and $\E b_i=1/2$.

Put $p=\sum_i p_i$ and $b=\sum_i b_i$. Since $\beta R\le1$,
Jensen's inequality gives
\[
  \E[\beta^{-p}R^b]
  \ge (1/(\beta R))^{\E p}R^{\E(p+b)}
  \ge (1/(\beta R))^{2j}R^{2j+j/6}=\beta^{-2j}R^{j/6}.
\]
The product of the $W'_v$ over single letters is independent of
the order. Multiply \eqref{eq:pay} over the rows, average over the
order and integrate over realizations. The preceding lower bound and
the upper bound for the integral of $\prod Q_i$ give \eqref{eq:reveal}.

For each choice of types the absolute contribution is therefore at
most
\[
   C_1^j e^{-n\tau/2}R^{-j/6}
\]
by \eqref{eq:single}, $\binom nj\beta^{2j}\le e^j$ and
$\lambda^{n-j}\le e^{-(n-j)\tau}$, with $\alpha$ small.
Choose a fixed integer $R_0$ with $4C_1R_0^{-1/6}\le1/2$,
then $\alpha$ with $\sqrt{3\alpha}R_0\le1/48$, then
$\eps_*$ as required by the preceding estimates and
$\sqrt{2\eps_*}R_0\le1$. Use $R=R_0$ for $j\ge R_0$ and $R=1$
otherwise. This gives
\begin{equation}\label{eq:tails}
 \text{sum of absolute contributions at degree } j
       \ \le C_2\,2^{-j}e^{-n\tau/2}
\end{equation}
also at $j=0$. In particular \eqref{eq:all} follows.

\subsection{The surviving words}
By \eqref{eq:tails} it suffices to work at fixed $j\ge1$ and
$n\tau\le K$ for a fixed $K$. In the preceding argument omit the last
term of $Q_i$ and give no bonus for copies. We may now take
$R=n^{1/4}$, since only that term needed $R\le j$ and the other
conditions hold eventually. The proof gives the same mean gain
for every row except a triple paired with one identical triple and
disjoint from all other rows. Such a row still has $\E p_i=2$.
Even one row outside these pairs gives $\E(p+b)\ge2j+1/6$, so
the same argument gains $R^{1/6}$. Consequently the contribution of realizations with even one row
outside such a pair is $O_{j,K}(R^{-1/6})$ after multiplication by
the binomial coefficient. Indeed the order average applies pointwise
on this set, and the integral of the positive majorant over the set
is bounded by its unrestricted integral.

Suppose now that the law comes from a Latin square. We need only
consider $j=2r$ triples in disjoint identical pairs. Each present
letter has multiplicity two. At $V=1$ its factor in \eqref{eq:word}
is $a_v(a_v^2-2)=-a_v+O(D_v)$. The sign $(-1)^{\sum l_i}$ is positive,
and the $3r$ present letters give a sign $(-1)^r$. Including the
global phase, the projected word thus equals
\[
 (-1)^r Z(u)+O_j\left(n^{-1}+\sum_{v\ {\rm present}} D_v\right).
\]
Here the absent product is bounded in terms of $j$, and no coordinate
has been divided out.

For a prescribed pairing the mass of equality within each pair is
$n^{-2r}$. Conditionally, the $r$ cells are uniform and independent.
Their probability of any common letter between different pairs is
$O_j(1/n)$. The expected sum of the $D_v$ on these cells is
$O_j(\tau)$. Also
\[
 \E_\mu |u(p)-1|^2
  \le (1+4\tau)^3-2\lambda+1\le30\tau ,
 \qquad |\omega(p)-1|\le 2|u(p)-1|.
\]
The first bound uses $|u_v|^2\le\lambda^{-2}\le1+4\tau$ and
$\E u(p)=\lambda$. The second follows by comparing a complex
number and its phase with $1$, including a zero. Thus dropping
the row phases costs $O_j(\sqrt\tau)$ in conditional expectation.
Replacing $\lambda^{n-j}$ by $\lambda^n$ costs at most $j\tau$.
The number of pairings is $(2r)!/(2^r r!)$ and
$\binom n{2r} n^{-2r}\to 1/(2r)!$. The contribution at degree
$2r$ is therefore
\[
 \frac{(-1)^r}{2^r r!}\lambda^n Z(u)+o_{r,K}(1).
\]
This includes degree zero. First truncate the geometric tail, then
exclude $n\tau>K$ at cost $O(e^{-K/2})$ by \eqref{eq:tails} and
$|\lambda^n Z|\le e^{-K}$. The finite sum converges uniformly in the
remaining parameters, and the exponential series gives
\eqref{eq:latin}. This completes the proof of \cref{prop:sum}.